\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=25mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,microtype,xcolor,fancyhdr}
\usepackage[scaled=.90]{helvet}

\usepackage{hyperref}
\definecolor{navy}{HTML}{182E42}
\definecolor{sea}{HTML}{00645D}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdftitle={Nonadaptive permutation recovery by subset-image queries},pdfauthor={Eli Katz},
 pdfsubject={Combinatorics, perfect matchings and separating families}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{\color{navy}\bfseries Nonadaptive permutation recovery\\by subset-image queries}
\author{Eli Katz}
\date{28 December 2026}
\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\vspace*{-14mm}
{\let\newpage\relax\maketitle}
\thispagestyle{plain}
\begin{abstract}
An unknown bijection between two labelled sets of size $n$ is to be identified by a fixed list of yes-or-no questions. Each question asks whether the image of one specified subset equals another specified subset. We prove that the minimum length of such a list is $(n-1)^2$ for every $n\ge 1$. The value for individual entries of the permutation matrix is known from global forcing for perfect matchings. Our result shows that mixing queries of arbitrary subset sizes cannot lower it. The proof counts the questions that remain informative after fixing one image, then uses the resulting local inequalities to find either an indistinguishable pair or a smaller counterexample.
\end{abstract}

\section{The problem}
Let $L$ and $R$ be labelled sets of the same positive cardinality $n$. We call their elements rows and columns. A query $(A,B)$, with $A\subseteq L$ and $B\subseteq R$, returns the single bit
\[
                 \mathbf 1\{\pi(A)=B\}
\]
for an unknown bijection $\pi:L\to R$. A list \emph{separates} if any two distinct bijections have different answer strings. All queries are chosen before any answers are received. Write $F(n)$ for the least length of a separating list.
\begin{theorem}\label{main}
For all $n\ge 1$, $F(n)=(n-1)^2$. The minimum can be attained using only singleton queries.
\end{theorem}
A singleton query asks whether $\pi(i)=j$. Its answer records whether the edge $ij$ belongs to a hidden perfect matching of $K_{n,n}$. The singleton minimum is precisely the global forcing number for these matchings. It follows from Do\v{s}li\'{c}~\cite[Proposition~6]{doslic} and is stated explicitly by Vuki\v{c}evi\'{c} et al.~\cite[Theorem~20]{vuk} in their treatment of maximal matchings. Every maximal matching here is perfect.

The contribution of Theorem~\ref{main} is the lower bound for arbitrary mixtures of queries. The distinction begins at $n=4$. Unequal sizes give a constant answer, and replacing both sets by their complements preserves every answer. For $n\le3$ these observations reduce each informative query to a singleton.

\head{Proof idea}
A larger query can distinguish some pairs of matchings missed by an entire list of entry queries. Its weakness appears when one image is fixed. If the prescribed row and column disagree in membership, the query becomes useless. Counting these losses at every cell forces strong restrictions on the unqueried entries. We show that they either permit an invisible switch of two images or leave too few queries on a smaller square. A final matching argument treats a single larger query.

\newpage
\section{What a query can detect}
\head{The known entry bound}
For entry queries alone, a list separates exactly when the unqueried cells form a forest \cite[Theorems~6 and~20]{vuk}. On any cycle the two alternating matchings extend by the same bijection off the cycle, giving identical replies. Conversely, the symmetric difference of two distinct perfect matchings contains a cycle. Since a forest on $2n$ vertices has at most $2n-1$ edges, at least $(n-1)^2$ queries are needed. Asking every entry outside one row and one column suffices by the row and column sums \cite[Lemma~18]{vuk}. This proves the upper bound in Theorem~\ref{main}. Also, every cycle here is nice, since deleting its vertices leaves a complete bipartite graph with equal parts and hence a perfect matching. Thus \cite[Proposition~6]{doslic} gives the same singleton value $|E|-|V|+1$.

\head{A cycle that a larger query detects}
At $n=4$, leave unasked just the eight-cycle $(i,i),(i,i+1)$ for $1\le i\le4$ with $4+1=1$. Any collision must use the entire cycle. Thus the only indistinguishable pair in one-line notation is
\[
              1234,\qquad 2341.
\]
The query $\pi(\{1,2\})=\{1,2\}$ splits this pair. This gives a mixed optimum once the lower bound is proved. A cycle alone cannot exclude a shorter mixed list.

\head{Equivalent questions}
Take disjoint copies of $L$ and $R$. For $|A|=|B|$, the following conditions on the hidden matching are equivalent.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item $\pi(A)=B$.
\item No edge crosses the cut with shore $A\cup B$.
\item The rectangle $A\times(R\setminus B)$ is empty of matching edges.
\item The $n$ vertices in $A\cup(R\setminus B)$ meet each matched pair exactly once.
\end{enumerate}
Item~3 gives $\pi(A)\subseteq B$, hence equality. Item~4 describes an independent set of size $n$. All $n$-sets have this form, and a cut with unequal numbers of rows and columns on one shore must meet the matching. Thus our minimum also applies to arbitrary cut emptiness and to independence tests on $n$ vertices.

Arbitrary rectangles would allow $(n-1)\lceil\log_2 n\rceil$ queries, only six at $n=4$. Give columns distinct binary codes. For each of $n-1$ rows and each bit, test that row against all columns with the bit set. The last image follows by elimination. See Kuperberg~\cite{kuper}.

\head{Related learning models}
Alon et al.~\cite{alon} give a quadratic nonadaptive lower bound for learning perfect matchings by independence tests on arbitrary sets without a supplied bipartition. Here the sides are known. Rank queries \cite{cl} count how many parts of a partition a set meets. For a partition into pairs, item~4 tests only whether the set meets all $n$ pairs. Adaptive edge queries \cite{msz} allow sequential recovery in at most $n(n-1)/2$ steps.

\head{Setwise distinguishability}
Write $M_{\pi,(A,B)}=\mathbf1\{\pi(A)=B\}$. Haviv~\cite[Theorem~2 and Lemma~4]{haviv} studies the largest identity submatrix of $M$, of order $2^{(2-o(1))n}$. Each selected permutation has a private witness among the selected rows. Here we minimise the number of columns distinguishing \emph{all} $n!$ rows. Indeed for $n\ge3$ no column singles out a row among all permutations, since each nonempty support has size $k!(n-k)!\ge2$ for $k=|A|$.

\newpage
\section{Fixing one image}
We prove the lower bound by strong induction. Section~1 and the entry bound cover $n\le3$. Fix $n\ge4$ and suppose the lower bound holds at every smaller positive size. If a shorter list separates, discard constants, take simultaneous complements where necessary to ensure $1\le k=|A|=|B|\le n/2$, then discard repetitions. At $k=n/2$ identify a query with its simultaneous complement. The list still separates. Adding unused entry queries preserves separation, so we may assume exactly $(n-1)^2-1=n(n-2)$ queries with all entries distinct. We will derive a contradiction.

\head{Restriction principle}
Fix the bijection outside a square $U\times V$, where $|U|=|V|=m$ and $1\le m<n$. More precisely, prescribe a bijection from $L\setminus U$ onto $R\setminus V$. If it fails to map $A\setminus U$ onto $B\setminus V$, the answer to $(A,B)$ is always no. Otherwise the query becomes $(A\cap U,B\cap V)$ on the square. Hence each query contributes at most one informative query, and at least $(m-1)^2$ must remain by induction.

\head{Notation}
Call a query of size at least two \emph{larger}. Let $t$ be their number and $K=\sum_q k_q$ their total size, counting just the row side. Sums over $q$ run through the larger queries. The entry bound gives $t>0$. The graph $G$ of unqueried cells has $D=2n+t$ edges. For each vertex $i$ on either side let
\[
 d_i=\deg_G(i),\qquad r_i=\#\{q:i\in q\},\qquad p_i=2-d_i+r_i ,
\]
where membership refers to the appropriate side. On each side $\sum_i p_i=K-t>0$. For a row $i$ and column $j$ let $h_{ij}$ be the indicator of $ij\in G$ and let $r_{ij}$ count larger queries containing both.

\head{The local inequality}
Fix $\pi(i)=j$. The remaining square contains $D-d_i-d_j+h_{ij}$ unqueried cells. Exactly $r_i+r_j-2r_{ij}$ larger queries contain just one of $i,j$ and become constant. Applying the restriction principle gives
\[
 (n-2)^2\le (n-1)^2-D+d_i+d_j-h_{ij}+t-r_i-r_j+2r_{ij}.
\]
Substitution, followed by summation over $j$, yields
\begin{align}
 p_i+p_j+h_{ij}&\le1+2r_{ij},\label{local}\\
 n(p_i-1)+K-t+d_i&\le2\sum_{q\ni i} k_q. \label{row}
\end{align}
The same inequalities hold with the sides interchanged.

\head{Summing the inequalities}
Rearranging \eqref{row} gives
\begin{equation}
 (n-1)d_i\ge n+K-t+\sum_{q\ni i}(n-2k_q).\label{degree}
\end{equation}
In particular $d_i\ge2$. Summing \eqref{row} over all rows and using $\sum_i d_i=2n+t$ gives
\begin{equation}
 2\sum_q k_q(n-k_q)\le n(n-2)+(2n-1)t.\label{total}
\end{equation}
On $2\le k\le n/2$ we have $k(n-k)\ge2(n-2)$ and $(k-2)(k-n/2)\le0$. Applying the two bounds separately in \eqref{total} gives
\begin{equation}
        (2n-7)t\le n(n-2),\qquad (n-4)(K-n)\le2n-t. \label{ends}
\end{equation}

\newpage
\section{Bounding the total size}
The following step keeps the error in $K$ bounded independently of $n$. The small cases matter because the second inequality in \eqref{ends} gives no control of $K$ at $n=4$.

\begin{lemma}\label{size}
The larger queries satisfy $K\le n+2$.
\end{lemma}
\begin{proof}
First take $n\ge5$ and suppose $K\ge n+3$. If $t\le4$, then $K-t\ge n-1$ and \eqref{degree} forces $d_i\ge3$ everywhere. This contradicts $D=2n+t<3n$.

For $t\ge5$, the second inequality in \eqref{ends} gives $3(n-4)\le 2n-t$, so $n\le7$. The first inequality excludes $n=6$ and forces $t=5$ with equality at $n=5,7$. Equality in $k(n-k)\ge 2(n-2)$ now forces every $k_q=2$, so $K=10$ and $D=2n+5$. Also \eqref{total} is tight. It was obtained by summing the local inequalities, so every instance of \eqref{local} is tight. Reducing modulo two gives
\[
              h_{ij}=1\quad\Longleftrightarrow\quad p_i\equiv p_j\pmod 2 .
\]
Thus $G$ is the union of complete bipartite graphs between corresponding parity classes. Both parities occur on each side. If all rows had one parity, columns of the other parity would be isolated. All columns would then have the same parity as the rows and $D=n^2$, a contradiction. The column argument is symmetric. At $n=5$, $K\ge2t=10$ makes every degree at least three by \eqref{degree}, so two classes cannot fit. At $n=7$ each class has size at least two. If the even classes have sizes $a,b$, then
\[
           D=ab+(7-a)(7-b)\ge20\qquad(2\le a,b\le5),
\]
by minimising at the corners. But $D=19$.

It remains to handle $n=4$. Here $K=2t$ and $d_i\ge\lceil(4+t)/3\rceil$. Comparing four times this bound with $8+t$ excludes $t=3,6,7$. For $t\le2$ the claim holds. For $t=8$ all queries are doubletons, each true on four permutations. But 24 distinct binary strings of length eight have total weight at least $8+2\cdot15=38$, since at most one has weight zero and at most eight have weight one. The queries supply only 32 ones.

For $t=4,5$ every degree is at least three, so the tested entries are a partial matching. Relabel to put them on the diagonal. The nine derangements all answer no there. The number of these derangements satisfying one doubleton query can be read off from the two bijections $A\to B$ and $A^c\to B^c$.
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Condition & Hits & Reason\\
\midrule
$B=A$ & 1 & Both pairs must swap.\\
$B=A^c$ & 4 & Each direction has two choices.\\
$|A\cap B|=1$ & 1 & Avoiding a fixed point forces each bijection.\\
\bottomrule
\end{tabular}
\end{center}

Each four-hit query is invariant under inversion, since mapping $A$ onto $A^c$ also maps $A^c$ onto $A$. The six four-cycles form three inverse pairs, so at least three one-hit queries are needed to separate the partners. With $s\le2$ four-hit queries we obtain at most $2^s+5-s\le7$ answer strings, since each one-hit query adds at most one class. This contradicts separation of all nine.
\end{proof}

\newpage
\section{How the larger queries cover vertices}
We first bound $p_i$ from above. Queries missing $i$ contribute at least $2(t-r_i)$ to $K$. Therefore \eqref{row} implies
\[
 n(p_i-1)+K-t+d_i\le 2K-4(t-r_i).
\]
Substituting $d_i=2+r_i-p_i$ gives
\begin{equation}
          K\ge n(p_i-1)+3(t-r_i)+2-p_i. \label{high}
\end{equation}
For $p_i\ge3$ this would give $K\ge2n-1>n+2$. Hence $p_i\le2$ for every vertex. Call a vertex \emph{high} if $p_i=2$ and \emph{positive} if $p_i>0$. A high vertex has $r_i=t$, $d_i=t$, $K\ge n$ and $t\ge2$ by \eqref{high}, Lemma~\ref{size} and the minimum degree bound.

We will use the following switch repeatedly. If two rows have two common neighbours in $G$, assign them to those columns in the two possible ways and complete identically elsewhere. All entry answers agree. A larger query can distinguish the two bijections only if it contains exactly one of the two rows and exactly one of the two columns. In particular two high rows cannot have two common neighbours. The same holds for columns, by replacing $\pi$ by $\pi^{-1}$.

\begin{lemma}\label{single}
There is at most one high vertex on each side.
\end{lemma}
\begin{proof}
Let $i$ be a high row, so $r_{ij}=r_j$ for every column $j$. Suppose first that $t\ge3$. If a neighbour $j$ has degree two, then $p_j=r_j$ and \eqref{local} gives $r_j\ge2$. Thus $j$ is high, contradicting $d_j=2<t$. Each of the $t$ neighbours has degree at least three. Since the column degree excess over two is exactly $t$, these neighbours are precisely the degree-three columns, and all other columns have degree two. A second high row would have the same neighbours.

For $t=2$, both queries have size $n/2$ because $n\le K\le n$. Equality holds in \eqref{row} for $i$, hence in every instance of \eqref{local} at $i$. This gives
\begin{equation}
                     d_j=3-r_j+h_{ij}. \label{label}
\end{equation}
Once again all high rows would have the same neighbourhood. The switch excludes two such rows in either case. Transposition proves the column assertion.
\end{proof}

\head{Coverage}
By \eqref{local}, a positive row and a positive column must occur together in some larger query. Every positive vertex occurs at least once, since $d_i\ge2$. If it occurs just once, then $p_i=1$, $d_i=2$ and its sole larger query contains every opposite positive vertex. Put $S=K-t$. Each side has at least $S-1$ positive vertices by Lemma~\ref{single} and $\sum p_i=S$.

The next two sections use coverage in different ways. A high vertex forces the degree pattern on the opposite side when $t\ge3$. In the absence of high vertices there are at least $S$ positives on each side, so their incidence counts leave little freedom for the larger queries.

\newpage
\section{Excluding high vertices}
By symmetry suppose there is a high row $i$.

\head{At least three larger queries}
Suppose $t\ge3$. As in Lemma~\ref{single}, the $t$ neighbours of $i$ have degree three and every other column has degree two. Such a degree-two column $j$ exists because $2t\le K\le n+2$ and $n\ge4$. Then $p_j=r_j$, and \eqref{local} with $i$ gives $r_j\ge1$. It cannot be high as $d_j<t$, so $r_j=1$.

Its sole larger query, of size $k$, contains all positive rows. Hence
\[
                 k\ge S-1=K-t-1\ge k+t-3 .
\]
It follows that $t=3$, both other larger queries have size two and $S=k+1$. The selected $k$ rows are exactly the positive rows. Their sum of $p$ is $k+1$, so all other rows have $p=0$. Each neighbour of $j$ must therefore belong to these $k$ rows by \eqref{local}, since a neighbour $u$ outside them would give $p_u+p_j+h_{uj}=2$ and $r_{uj}=0$.
Neither neighbour is the high row. Thus $k\ge3$. Every degree-two column must use this same query, the only one large enough to contain all positive rows. We have $n-3\le k\le n/2$ and $k\ge3$, forcing $n=6$, $k=3$. Two degree-two columns now have the same two neighbours and identical query memberships. The switch contradicts separation.

\head{Two larger queries}
Both queries have size $n/2$. Label each vertex by its two membership bits. Complementing both sides of either query preserves all answers and its size $n/2$. The new list still meets the conditions of Section~3, with the same $G,t,K$, so the preceding results apply in either orientation. Any chosen degree-two vertex $u$ can thus be given label $11$, making it high in the new orientation. By Lemma~\ref{single}, degree-two labels on the same side are distinct. In this orientation $r_v=2-\operatorname{dist}(u,v)$ for every opposite vertex $v$, where the Hamming distance between the labels is independent of orientation. Thus \eqref{label} gives
\begin{equation}
                 d_v=1+\operatorname{dist}(u,v)+h_{uv}. \label{dist}
\end{equation}
Opposite degree-two labels cannot be complements. Each side has at least $n-2$ degree-two vertices, since its total degree excess is two. The degree-two row labels and the complements of the degree-two column labels are disjoint subsets of four labels. Hence $2(n-2)\le4$, forcing $n=4$ and degrees $2,2,3,3$ on each side.

The two degree-three rows have at least two common neighbours. Choose two of them. There are two bijections between the two remaining rows and the two remaining columns. For each of these completions the switch on the chosen rectangle must be detected. A doubleton query splitting both pairs can detect the switch for only one completion, since it requires a specified outside row to map to a specified outside column. Thus both queries must split the degree-three rows. Each consequently splits the degree-two rows as well.

The two degree-two row labels are therefore complementary. The two degree-two column labels must be the other two labels. Across these sets the distance is always one, so \eqref{dist} gives no edges between degree-two vertices. The degree-two rows join both degree-three columns and conversely. These two disjoint squares yield four perfect matchings in $G$. The column labels of degree two are also complementary. Thus each query selects one row and one column in each square, so it is true on exactly one of the four matchings. The two queries yield at most three answer strings, a contradiction.

\newpage
\section{Completing the induction}
We now have $p_i\le1$ everywhere. Each side has at least $S=K-t$ positives.

\head{One larger query}
For $t=1$ there is one vertex of degree three on each side and all others have degree two. Denote these vertices by $a$ and $b$, respectively. Remove any one edge at row $a$ and any one edge at column $b$, possibly the same edge. A set of $s$ rows retains at least $2s-1$ incident edges. Indeed, if it contains $a$ it starts with $2s+1$ and loses at most two, and otherwise it loses at most one. All remaining column degrees are at most two. Thus the set has at least $s$ neighbours and Hall's theorem gives a perfect matching after the deletions.

Consequently $G$ has at least three perfect matchings. If there were only one or two, deleting the edge of the first at $a$ and the edge of the second (or the same matching) at $b$ would destroy them all. All these matchings answer no on every tested entry. One further bit cannot separate them.

\head{Every positive occurs at least twice, with $t\ge2$}
On either side $K\ge2S=2(K-t)$. Since $K\ge2t$, equality holds. All larger queries are doubletons. There are exactly $t$ positive vertices on each side. Each occurs twice and has degree three. The others have $r_i=p_i=0$, because the positives exhaust all incidences and their $p$ values sum to $S$. By \eqref{local}, all neighbours of positives are positive. In particular $t\ge3$.

Restrict to the square of positive vertices, fixing any bijection between its complements. Since $2t\le n+2$, we have $t<n$. There are at most $t^2-3t$ tested entries inside and $t$ larger queries. Their total $t^2-2t$ is less than $(t-1)^2$, contradicting induction.

\head{A positive occurs once, with $t\ge2$}
By symmetry take a row whose sole larger query is $Q=(A,B)$, of size $k$. Coverage gives
\[
                     k\ge S=K-t\ge k+t-2.
\]
Therefore $t=2$, the other query $(C,E)$ has size two and $k=S$. The positive columns are exactly $B$ and all other columns have $p=0$.

If $B\subseteq E$, then $B=E$ and $k=2$. Every positive row has all its neighbours in $B$ by \eqref{local}, hence is adjacent to both columns. There are at least two positive rows and neither query splits the columns. The switch is invisible.

Otherwise a positive column occurs only in $Q$. By the same argument $A$ is the set of positive rows and all remaining rows have $p=0$. Set $x=|A\cap C|$ and $y=|B\cap E|$. Each of the $k-x$ rows exclusive to $Q$ has both neighbours in $B$ by \eqref{local}. Each shared row has degree three and at most $2-y$ neighbours outside $B$, since these must lie in $E$. Counting by rows, and then by columns, gives
\[
 \begin{split}
 |G\cap(A\times B)|&\ge\max\{2(k-x)+x(1+y),\,2(k-y)+y(1+x)\}\\
                    &=2k+xy-\min(x,y)\ \ge\ 2k.
 \end{split}
\]
Fix a bijection from $L\setminus A$ onto $R\setminus B$, leaving $A\times B$ free. Query $Q$ is constant. If $x\ne y$, the other query is impossible, and if $x=y=0$ its answer is fixed outside. For $x=y=1$, choose the outside bijection to miss the prescribed outside match, possible since $n-k\ge2$. If that match were present, the other query would survive as an entry query and the count alone would not give a contradiction. Finally, if $x=y=2$ the displayed bound gives at least $2k+2$ omissions, more than enough to pay for the one remaining query. In every case at most $k^2-2k$ informative queries remain. This contradicts the lower bound $(k-1)^2$ on the smaller square, completing the proof of Theorem~\ref{main}.\hfill$\square$

\newpage
\section*{Formal verification}
The Lean~4.34.1 theorem \texttt{P9.theorem\_B} states both bounds for arbitrary finite row and column types of equal positive size. The test family is indexed by a fixed finite type. Two bijections must be equal if they give the same answer to every query. The upper witness uses singletons. The supporting result \texttt{P9.square\_exact} uses the equivalent formulation
\[
               \pi(A)=B\quad\Longleftrightarrow\quad
               \forall i\in L,\ \bigl(i\in A\ \Longleftrightarrow\ \pi(i)\in B\bigr).
\]

The formal proof follows a different division into cases. In particular, at size four it checks a finite certificate that seven more queries cannot suffice once a doubleton is fixed by relabelling. The certificate is verified by kernel reduction. The argument in the preceding sections requires no computation. The Lean sources and replay instructions are available from the author on request. The build used mathlib commit \texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}.

\head{Acknowledgements}
My interest in how much can be recovered from partial information grew out of a wider study of letters and numbers in Kabbalah. I remember with gratitude Amos J.~Wittenberg, of blessed memory, whose work on the Fibonacci pattern in the \emph{milui} of Aleph helped inspire that inquiry. My hope is that this work may, in some small measure, help to reveal the unity of Hashem (\emph{Yichud Hashem}).

\begingroup\small
\head{Provenance}
Eli Katz directed the investigation. OpenAI models developed the mathematical arguments, formalisation and text, and assisted with the literature search and verification. Claude (Anthropic) reviewed two drafts, re-derived the arguments of Sections~3--7 and ran independent finite searches for $4\le n\le7$. Its literature search was limited. It did not inspect the \TeX{} sources or the Lean development. This preprint has not undergone human peer review.\par
\endgroup

\end{document}